\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage[hidelinks]{hyperref}
\usepackage{url}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\cj}[1]{\overline{#1}}

\title[Norm equations in multiplier fixed fields]{Norm equations in multiplier fixed fields and
1,341 rows of Gordon's difference set table}
\author{A. J. Johnson}
\date{Version 1.5, 3 January 2027. Not peer reviewed. Machine-written: no human has checked the
mathematics or the programs.}

\begin{document}

\begin{abstract}
We give a finite exact test for the nonexistence of an abelian $(v,k,\lambda)$ difference set. Put
$n=k-\lambda$ and map the group onto a cyclic group $C_m$ with $\gcd(m,n)=1$. After a translation
the image of the set is constant on the orbits of the group $H$ of residues modulo $m$ that are
powers of every prime divisor of $n$, so its value $\alpha$ at a faithful character lies in the
fixed field $F=\Q(\zeta_m)^H$ and satisfies $\alpha\cj\alpha=n$. The solutions are the vectors of
trace norm $[F:\Q]\,n$ in the finitely many ideals $I$ of $F$ with $I\cj I=(n)$, the shortest
nonzero vectors there, so they can be listed with no class group and no GRH. Fourier inversion
combines them with the images on the divisors of $m$; an empty list excludes a difference set in
the group. Record~3.0 of candidate corrections to D.~M.~Gordon's table (24 December 2026) excludes
\textbf{1,341} rows, listed as Open in Gordon's table on 22 December 2026, by this test or its
direct relatives. Zhang, Hang and Li were first public on 157 of them and D.~Schneider on 16; on
1,168 the record located no earlier source. On 1,256 rows the recorded deciding computation is an
instance of our theorem at the recorded quotient; 8 use further multipliers or primes of $n$ dividing $m$, and 77
combine images on several quotients. We index all rows, give full lift data for 443, rerun
\textbf{1,069} with a second, exact integer arithmetic for the lift, and \textbf{1,152} by
the route without class groups. The literature search was partial, and no human has checked the
mathematics or the programs. \emph{Human understanding: none.}
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A $(v,k,\lambda)$ difference set in a group $G$ of order $v$ is a $k$-subset $D$ such that every
nonidentity element of $G$ is a quotient $d d'^{-1}$ of elements of $D$ in exactly $\lambda$ ways.
Gordon's table of the La Jolla Combinatorics Repository~\cite{gordonlajolla} lists, for each
admissible key (parameters and abelian group), whether such a set exists. This note gives a
criterion that excludes a set from the arithmetic of one cyclic quotient of $G$, and reports on
the 1,341 rows of that table that record~3.0 of candidate corrections~\cite{rec30} excludes by it
or by its direct relatives.

\emph{Dates.} Row status here is dated. All 1,341 rows were listed as Open in Gordon's table at
its commits 83606cd (15 December 2026) and 38b9994 (22 December 2026). At commit 62cfe76 (30 December
2026) the table lists all of them as No, with comments that cite record~3.0 on 1,168 rows,
Zhang, Hang and Li on 157 and D.~Schneider on 16. Those entries follow the record and the sources
named there; they are not a separate check of the computations.

\emph{The criterion.} Map $G$ onto a cyclic group $C_m$ with $\gcd(m,n)=1$, $n=k-\lambda$. After a
translation, the image $A$ of $D$ is constant on the orbits of the group $H=M(n,m)$ of residues
modulo $m$ that are powers of every prime divisor of $n$ (\S\ref{sec:image}). Its value at a
faithful character is an integer $\alpha$ of $F=\Q(\zeta_m)^H$ with $\alpha\cj\alpha=n$; the
ideal $(\alpha)$ is one of finitely many, and all solutions can be listed (\S\ref{sec:norm}).
Inclusion and exclusion over the prime divisors of $m$ then recovers $A$ from $\alpha$ and the
images on the proper quotients (Theorem~\ref{thm:main}). If no vector survives at some level, no
difference set with the key exists. The steps are classical, and close relatives have been used before
(\S\ref{sec:credit}); this note states them as one finite exact test and reports its use on these rows. Section~\ref{sec:prop} treats
further multipliers and primes of $n$ dividing $m$, Section~\ref{sec:joins} the rows decided by
combining several quotients.

\emph{Results.} Table~\ref{tab:fam} gives the rows by the kind of quotient that decides them.
Table~\ref{tab:worked} gives five worked rows. The replay of \S\ref{sec:cert} reran the
1,101 rows decided at the reduction of one coordinate with $\gcd(m,n)=1$ from the key alone and
decided 1,069 of them; the other 240 rows were not in that replay. A second rerun, by the
route without class groups (Remark~\ref{rem:noclass}), covered all 1,341 rows and decided 1,152.
Rows that neither rerun decided rest on the record's own two programs and its critic review.

\section{Earlier work and credits}\label{sec:credit}

\emph{First public sources.} For every row the record names the first public source it located.
Of the 1,341 rows, 157 are cyclic Paley-Hadamard rows, that is $G=C_v$ and
$(v,k,\lambda)=(4n-1,2n-1,n-1)$, all with $v<10^6$. Record~3.0 adds 167 such rows; the
other 10 were decided by other methods and are not treated here. For all of them the
record credits Xiaojun Zhang, Ziyi Hang and Lingrui Li, arXiv:2612.19184v1 (submitted 10 December
2026)~\cite{zhl2026}, as the first public source: that paper states that no binary ideal sequence,
equivalently no cyclic Hadamard difference set, exists for any period up to $10^6$ outside the
three classical families. The credit is for that statement on the whole range; the record did not
audit its computations. On 35 of the 157 the record also notes an entry of Kishan Kumar in a
ledger of GSI-R-0019~\cite{kumar2026} (6 December 2026, withdrawn 7 December 2026). The other rows
are the noncyclic groups (1,070 rows, of them 315 with Paley-Hadamard parameters) and the
cyclic rows with general $(v,k,\lambda)$ (114 rows); for these the record names an earlier
source on 16 and located none on 1,168. On these 16 the record credits David Schneider (qedavid/solverz~\cite{solverz2026}) as first public: 14 by C96 (cube rule, 2026-11-24; keys printed 2026-11-30 in E21); 2 by Rule E (C89), RuleE.lean at commit 7dde84f2 (2026-11-23). On the two rows of Rule~E the record also lists the same result in his experiment E20 (commit 1609c81a, 30 November 2026). That the record's searches located no
earlier statement is not evidence that none exists.

\emph{The steps.} The first step, that the image is fixed by $H$ when $\gcd(m,n)=1$, rests on the
fact that an element $X$ of an integral group ring of a finite abelian group with $XX^{(-1)}=1$ is
$\pm$ a group element. It is classical: for units of finite order in integral group rings see
Higman~\cite{higman1940}, and Zhang, Hang and Li use the same step in the proof of their Theorem~2.
For translates fixed by multipliers see McFarland and Mann~\cite{mannmcfarland1965} and McFarland and
Rice~\cite{mcfarlandrice1978}; for the multiplier theorems see McFarland~\cite{mcfarland1970},
Lander~\cite{lander1983} and Beth, Jungnickel and Lenz~\cite[Chapter~VI]{bjl1999}. Images on
quotients and contracted multipliers are in Baumert~\cite{baumert1971} and Lander~\cite{lander1983};
the contracted multiplier theorem for cyclic groups is Theorem~3.2 of Baumert and
Gordon~\cite{baumertgordon2004}, who quote it from Baumert~\cite{baumert1971}. Turyn's
self-conjugacy argument~\cite{turyn1965} gives the congruence in step~(c) below. Nothing here uses
the multiplier conjecture, for which K\"olsch~\cite{kolsch2026} (4 December 2026) and, in the merged
manuscript that supersedes his preprint, Feng, Kang, K\"olsch, Schmidt and Xiang~\cite{fkksx2026}
(6 December 2026) give counterexamples in abelian groups. On cyclic
Hadamard difference sets with $v\le 10^4$, Baumert and Gordon~\cite[Section~4]{baumertgordon2004}
say that Song and Golomb~\cite{songgolomb1994} excluded all but 17 cases and that Kim and
Song~\cite{kimsong1999} eliminated four of those, and they give the status of the remaining ones in
their Table~5. The searches of Mossinghoff~\cite{mossinghoff2009} and Borwein and
Mossinghoff~\cite{borweinmossinghoff2014} for Barker sequences and circulant Hadamard matrices
restrict the order by arithmetic conditions; we read only the abstract of the second.

\emph{Earlier uses of the norm equation.} Baumert and Gordon~\cite[Section~3.1]{baumertgordon2004}
describe, with reference to Baumert~\cite{baumert1969,baumert1971}, how to factor $n$ in the
cyclotomic fields $\Q(\zeta_w)$, $w\mid v$, and to build the image modulo $x^w-1$ from those for the
divisors of $w$ or show that none exists; they say that Howard Rumsey used this approach to prove
the nonexistence of $(441,56,7)$ and $(891,90,9)$ difference sets. Yamamoto~\cite{yamamoto1963}
defined in 1963 the decomposition field of a cyclic difference set, which with $m$ in place of $v$
is the field $F$ used here, and derived the equation $4n=x^2+qy^2$ in cases where it leads to
$\Q(\sqrt{-q})$ (his Theorems~4 and~5). Schmidt~\cite{schmidt1999,schmidt2002} (see also Leung and
Schmidt~\cite{leungschmidt2005}) proved that a solution of $|X|^2=n$ in $\Z[\zeta_m]$ lies, up to a
root of unity, in $\Z[\zeta_{F(m,n)}]$ for an explicit divisor $F(m,n)$ of $m$; Baumert and Gordon
state this as their Theorem~3.4. That descent needs no multiplier and no difference set; here the
descent comes from the multiplier group, and the field $F$ need not be cyclotomic. For generalized
bent functions, Lv and Li~\cite[Section~5]{lvli2016} (April 2016) take $\beta\cj\beta=2^n$ to the
decomposition field of $2$ and exclude solutions by the relation that the classes of the primes
above $2$ must satisfy in its class group. Feng~\cite{feng2001}, known to us only as quoted by Liu,
Feng and Feng~\cite[Lemma~4]{liufengfeng2015}, proved in 2001 that a solution of
$\alpha\cj\alpha=2^n$ in $\Q(\zeta_m)$ gives one whose square lies in the decomposition field of
$2$. Arasu, Burkett and Linger~\cite{abl2006} excluded some abelian difference sets that were then
open by character theory, algebraic number theory and computation; record~3.0 notes on 128 of the
rows here that Gordon credits them on three other keys. Slides of Enge on joint work with
Schmidt~\cite{enge2017}, known to us only from a description, connect abelian difference sets with
relative norm equations in abelian number fields, ideal factorisation and the trace form.

Kumar~\cite{kumar2026} (6 December 2026) excluded the cyclic $(3439,1719,859)$ difference set by
listing the 576 possible ideals of the relative norm of a character value in the quartic subfield
of $\Q(\zeta_{181})$ and showing, with a class group certified by PARI/GP, that none is principal;
the same repository has a Lean proof of this case (7 December 2026).
Zhang, Hang and Li~\cite[Section~7]{zhl2026} use the valuations at the primes above $2$ in the fixed
field of the multiplier $16$, and a relative norm, for the period $140911$. Zhang and
Huang~\cite{zhanghuang2026} (2 December 2026) combine the images on several quotients of a cyclic
group by common refinement. For circulant weighing matrices, Sowers~\cite{sowers2026} (record issued
26 December 2026) describes character image multipliers and an inertia group descent over
$\Q(\zeta_{pm})/\Q(\zeta_m)$ for entries $\mathrm{CW}(p^am,p^2)$ with a ramified prime $p$, which is
close to the ramified case of Proposition~\ref{prop:mult}(iii). Here the multiplier group puts $\alpha$ itself in $F$, for every $n$
prime to $m$, and the same test is run on many rows and groups.

\section{The image on a coprime cyclic quotient}\label{sec:image}

Let $G$ be abelian of order $v$ and exponent $E$, written $G=C_{e_1}\oplus\dots\oplus C_{e_s}$, $D$ a
$(v,k,\lambda)$ difference set in $G$ and $n=k-\lambda$. Assume $1<k<v-1$ and $n>1$. In $\Z[G]$,
$DD^{(-1)}=n+\lambda G$. Let $\pi\colon G\to C_m$ be a surjective homomorphism, for example the
reduction of one coordinate $i$ modulo a divisor $m$ of $e_i$; let $h=v/m$ be the fibre size and
$A=\pi(D)$, with $a_g=|D\cap\pi^{-1}(g)|$. Then $0\le a_g\le h$, $\sum_g a_g=k$ and
\begin{equation}\label{eq:image}
AA^{(-1)} = n + \lambda h\, C_m \quad\text{in } \Z[C_m].
\end{equation}
In this section and the next two, $\gcd(m,n)=1$, and $m>1$ in every argument with characters or
multipliers; $m=1$ serves only as the initial list $(k)$. Let $H=M(n,m)$ be the set of residues $u$
modulo $m$ that lie in the subgroup $\langle q\rangle$ of $(\Z/m)^\times$ for every prime $q\mid n$.

\emph{One translate for all levels.} When $\gcd(n,v)=1$, $k$ is invertible modulo $E$ (by the
prime argument in (a)), and we take the unique translate of $D$ whose elements sum to $0$ in $G$.
Step (a) in $G$ itself, with $h=1$ and characters of $G$, shows that it is fixed by all of $M(n,E)$;
all its images are centred. Otherwise we centre the image at the chosen top level $C_m$ and lift the
translating element to $G$; this centres the images at all divisors of $m$ as well. From here on $D$
is this translate. Step (a) is applied afresh at each divisor $d>1$ of $m$, with $M(n,d)$; step (b)
is used only in the first case.

\begin{itemize}
\item[(a)] \emph{Centring and orbits.} Every prime dividing both $m$ and $k$ divides $n$ (since it
divides $v$ and $k$, hence $\lambda(v-1)=k(k-1)$, hence $\lambda$), so $k$ is a unit modulo $m$
and a translate of $D$ has an image of weighted element sum $0$. Then $A^{(u)}=A$ for every
$u\in H$. For a nonprincipal character $\chi$ of order $f\mid m$, $\sigma_u$ fixes every prime of
$\Q(\zeta_f)$ above $n$, so $\chi(A^{(u)})\cj{\chi(A)}$ is divisible by $n$; Fourier inversion
($\gcd(m,n)=1$) shows $X=A^{(u)}A^{(-1)}-\lambda h C_m$ is $n$ times an integral $Y$ with
$YY^{(-1)}=1$, so $Y$ is $\pm$ a group element. Its augmentation is $(k^2-\lambda v)/n=1$, so $Y$
is a single group element $s$. Multiplying by $A$ gives $YA=A^{(u)}$, and taking weighted element
sums gives $ks=0$, hence $s=0$.
\item[(b)] \emph{Fibres.} If $\gcd(n,v)=1$, $D$ is fixed by a generator $t$ of $M(n,E)$ (cyclic,
since $n>1$), and $a_g$ is a subset sum of the orbit sizes of the stabiliser of $g$ in
$\langle t\rangle$ on the fibre $\pi^{-1}(g)$.
\item[(c)] \emph{Self-conjugacy (local form).} If $q^a\,\|\, n$ and $-1$ is a power of $q$ modulo
$m$, then $a$ is even, and $q^{a/2}$ divides $\chi(A)$ at every prime above $q$ in the field of
$\chi$, for every nonprincipal character $\chi$ of $C_m$; this gives $m\,a_g\equiv k$ modulo the
product of these $q^{a/2}$~\cite{turyn1965}.
\end{itemize}
The admissible values at each orbit are the integers in $[0,h]$ allowed by (b), (c) and the moment
bound $L(a-r)^2\le\sum_g(a_g-r)^2$ on an orbit of size $L$, $r$ the integer nearest to $k/m$.

\section{The norm equation in the fixed field}\label{sec:norm}

Let $F=\Q(\zeta_m)^H$, of degree $f=\varphi(m)/|H|$, and $\alpha=\chi_1(A)=\sum_g a_g\zeta_m^g$.
$F$ is abelian, so it is totally real or a CM field, and complex conjugation restricts to an
automorphism of $F$.

\begin{lemma}\label{lem:norm}
$\alpha\in\OO_F$ and $\alpha\cj\alpha=n$. Every prime $q\mid n$ is unramified in $F$, and with
$a=v_q(n)$ the ideal $(\alpha)$ has exponents $e$ and $a-e$ at each pair $\{P,\cj P\}$ with
$P\neq\cj P$, and $a/2$ at each $P=\cj P$ (so $a$ is even if such a $P$ exists). Hence $(\alpha)$
is one of finitely many ideals $I$ with $I\cj I=(n)$, permuted by $\mathrm{Gal}(F/\Q)$.
\end{lemma}

\begin{proof}
By (a), $\sigma_u(\alpha)=\alpha$ for $u\in H$. Every unit $u$ gives a character of order $m$, so
$|\sigma_u(\alpha)|^2=n$ by \eqref{eq:image}; complex conjugation commutes with every $\sigma_u$,
so $\alpha\cj\alpha=n$. The rest is the factorisation of $(n)$ in $F$.
\end{proof}

\begin{remark}[Without class groups]\label{rem:noclass}
For $\alpha\in I$ with $I\cj I=(n)$, the arithmetic-geometric mean inequality gives
$\mathrm{Tr}_{F/\Q}(\alpha\cj\alpha)\ge f\,|N_{F/\Q}(\alpha)|^{2/f}\ge f\,N(I)^{2/f}=fn$, with
equality exactly when $\alpha\cj\alpha=n$. So the solutions in $I$ are the vectors of trace norm
$fn$ in the lattice $I$ with the integral positive definite form
$x\mapsto\mathrm{Tr}_{F/\Q}(x\cj x)$, in which no nonzero vector is shorter, and a short vector
search lists them with no class group, no units and no GRH. The set $\mathrm{Sol}(F)$ of all
$\alpha\in\OO_F$ with $\alpha\cj\alpha=n$ is the union of these lists over the ideals of
Lemma~\ref{lem:norm}. Several of the programs behind the record list $\mathrm{Sol}(F)$ this way;
the rerun of \S\ref{sec:cert} uses it on every row.
\end{remark}

\emph{Square roots, the route of the first replay.} If $(\alpha)=(\gamma)$ then $\alpha=\gamma u$
with $u$ a unit, and $\rho=u/\cj u$ has all conjugates of absolute value $1$, so it is a root of
unity. Writing $\rho=\zeta_w^{2j+\epsilon}$ ($w$ the number of roots of unity in $F$,
$\epsilon\in\{0,1\}$), $\alpha\zeta_w^{-j}$ is a square root of $\zeta_w^{\epsilon}n\gamma/\cj\gamma$.
The replay of \S\ref{sec:cert} computes every root in $F$ of $x^2-\zeta_w^\epsilon n\gamma/\cj\gamma$
exactly (\texttt{nfroots}), applies every automorphism of $F$ and every root of unity, and asserts
$\alpha\cj\alpha=n$ for each element of the resulting set. Given a generator, this step needs no
fundamental units. A generator $\gamma$ is found with \texttt{bnfisprincipal} and checked exactly
(the ideal it generates equals the listed ideal); that uses nothing about the class group. To
declare an ideal nonprincipal the class group must be proved, by \texttt{bnfcertify}; a level where
some ideal was declared nonprincipal and \texttt{bnfcertify} did not return $1$ decides nothing, and
nothing above it is decided.

\section{The lift through the divisors of \texorpdfstring{$m$}{m}}\label{sec:lift}

For $d\mid m$ let $A_d$ be the projection of $A$ to $C_d$. Inclusion-exclusion over the set $R$ of
prime divisors of $m$ gives, for every $g\in C_m$,
\begin{equation}\label{eq:lift}
m\,a_g=\sum_{\emptyset\neq S\subseteq R}(-1)^{|S|+1}\,d_S\,a_{d_S}(g\bmod d_S)+T(g),\qquad
d_S=m\Big/\prod_{r\in S}r,
\end{equation}
with $T(g)=\mathrm{Tr}_{\Q(\zeta_m)/\Q}(\alpha\zeta_m^{-g})=\sum_j b_j\,c_m(j-g)$, where
$\alpha=\sum_j b_jt^j$ in $\Z[t]/(t^m-1)$ and $c_m$ is Ramanujan's sum.

\begin{theorem}\label{thm:main}
Let $D$, $\pi$, $m$, $H$, $F$ be as above. For every prime $r\mid m$ let $\mathcal I_{m/r}$ be a set
of vectors on $C_{m/r}$ containing the image of $D$, obtained by this theorem recursively from
$\mathcal I_1=\{(k)\}$. Then the image $A$ of $D$ on $C_m$ is among the vectors given by
\eqref{eq:lift} from a tuple $(z_r)\in\prod_r\mathcal I_{m/r}$ with pairwise equal projections to
$C_{m/(rr')}$ and some $\alpha\in\mathrm{Sol}(F)$, that have integer entries in the admissible value
sets, are constant on the $H$-orbits and satisfy \eqref{eq:image}. If for some chain of levels this
set is empty, there is no $(v,k,\lambda)$ difference set in $G$.
\end{theorem}

\begin{proof}
The characters of order dividing $d$ are those of $C_d$ pulled back, so Fourier inversion on $C_d$
gives $\sum_{\mathrm{ord}\chi\mid d}\chi(A)\cj{\chi(g)}=d\,a_d(g)$; inclusion-exclusion over the
sets $\{\chi:\mathrm{ord}\chi\mid m/r\}$ isolates the characters of order $m$, whose sum is
$T(g)$. The true projections lie in the $\mathcal I_{m/r}$ by induction and agree on common
quotients, $\alpha\in\mathrm{Sol}(F)$ by Lemma~\ref{lem:norm}, and each filter removes only vectors
that are not images.
\end{proof}

\section{Further multipliers, and primes of \texorpdfstring{$n$}{n} dividing \texorpdfstring{$m$}{m}}\label{sec:prop}

The 156 rows decided on a cyclic quotient given by a linear form on the primary decomposition of
$G$ satisfy the hypotheses of Theorem~\ref{thm:main} on 148 rows. On 3 the deciding
computation uses more multipliers than $M(n,d)$, and on 5 the level $m$ shares a prime with
$n$ (on 4 of these Proposition~\ref{prop:mult}(i) gives no multiplier). These rows rest on the following statement.

\begin{proposition}\label{prop:mult}
Let $D$ be a $(v,k,\lambda)$ difference set in $G$ as in \S\ref{sec:image}, with $n>1$.
\begin{enumerate}
\item[(i)] Let $n_1\mid n$ with $n_1>\lambda$ and $\gcd(n_1,v)=1$, and let $t$ be an integer with
$t\equiv p^{j_p}\pmod E$ for some $j_p\ge0$, for every prime $p\mid n_1$. Then $t$ is a numerical
multiplier: $D^{(t)}=Dg$ for some $g\in G$. So the group $H^*$ modulo $E$ generated by all such $t$,
over all such $n_1$, consists of multipliers.
\item[(ii)] If $\gcd(k,v)=1$, the translate of $D$ with element sum $0$ is fixed by $H^*$. In any
case, for one multiplier $t$ some translate of $D$ is fixed by $\langle t\rangle$.
\item[(iii)] Let $D$ be a translate fixed by a group $H'$ of multipliers, $\pi\colon G\to C_m$
surjective with $m>1$, and $H'_m$ the image of $H'$ modulo $m$. Then Theorem~\ref{thm:main} holds
for $\pi(D)$ with $H'_m$ in place of $H$, with the value sets of (b) for $H'$, with step (c) only
for the primes $q\nmid m$, and with Lemma~\ref{lem:norm} changed as follows: a prime $q\mid n$ may
ramify in $F=\Q(\zeta_m)^{H'_m}$, and then $a$ is replaced by $a\,e(P)$, $e(P)$ the ramification
index of $P$ over $q$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) This is the second multiplier theorem~\cite[Chapter~VI]{bjl1999}, \cite{lander1983}; we recall
the proof. Put $X=D^{(t)}D^{(-1)}$ and $S=X-\lambda G$. Since $\gcd(t,v)=1$, $G^{(t)}=G$ and
$XX^{(-1)}=(n+\lambda G)^2$, which gives $SS^{(-1)}=n^2$ and $\mathrm{aug}(S)=k^2-\lambda v=n$. For a
nonprincipal character $\chi$ of $G$, $\chi(S)=\sigma_t(\chi(D))\,\cj{\chi(D)}$ in $\Q(\zeta_E)$.
For $p\mid n_1$, $p\nmid E$ and $\sigma_t$ is a power of the Frobenius at $p$, which fixes every
prime $P$ above $p$; so $v_P(\chi(S))=v_P(\chi(D)\cj{\chi(D)})=v_P(n)\ge v_P(n_1)$, and $p$ is
unramified, so $n_1$ divides $\chi(S)$. It also divides $\chi_0(S)=n$. Fourier inversion, with
$\gcd(n_1,v)=1$, shows that $n_1$ divides every coefficient of $S$. These are at least $-\lambda>-n_1$,
so they are nonnegative, and $T=S/n_1$ has nonnegative integer coefficients with
$\sum_gT_g=n/n_1$ and $\sum_gT_g^2=(n/n_1)^2$ (the coefficient of $1$ in $TT^{(-1)}$). Hence
$T=(n/n_1)g$ for one $g$, $X=ng+\lambda G$, and multiplying by $D$ gives
$nD^{(t)}+\lambda kG=ngD+\lambda kG$, that is $D^{(t)}=gD$. Multipliers form a group.

(ii) If $\gcd(k,v)=1$, the element sum of $Dg$ is $s(D)+kg$, which takes the value $0$ for exactly
one $g$; for $t\in H^*$, $(Dg)^{(t)}$ is a translate with element sum $t\cdot0=0$, so it is $Dg$. In
general, the translates of $D$ are pairwise distinct (a set fixed by a nonzero translation is a
union of cosets, and then some nonidentity element would have $k>\lambda$ representations), so they
are the blocks of a symmetric design on the points $G$ with invertible incidence matrix $N$
($NN^{T}=n I+\lambda J$). The map $x\mapsto x^t$ permutes points and blocks and preserves incidence,
so its permutation matrices satisfy $Q=N^{-1}PN$; equal traces give as many fixed blocks as fixed
points, and it fixes the identity, so it fixes a block $Dg$. Then $\langle t\rangle$ fixes $Dg$.

(iii) $\pi(x^u)=u\,\pi(x)$, so $\pi(D)$ is constant on the orbits of $H'_m$, its value $\alpha$ at a
faithful character lies in $\OO_F$, and $\alpha\cj\alpha=n$ by \eqref{eq:image} as in
Lemma~\ref{lem:norm}; at a prime $P$ above $q$ the exponents of $(\alpha)$ and $(\cj\alpha)$ add up
to $v_P(n)=a\,e(P)$. The fibre argument of (b) uses only that $D$ is a union of $H'$-orbits. The
lift \eqref{eq:lift} and the proof of Theorem~\ref{thm:main} do not use $\gcd(m,n)=1$.
\end{proof}

The larger group matters. For \texttt{DS(14641,3600,885,[121,121])}, $n=2715=3\cdot5\cdot181$ and
$\lambda=885$; $n_1=905$ and $n_1=n$ are admissible, and $H^*$ has order $55$ modulo $121$. At $C_{11}$
(coordinate 1) both $M(n,11)$ and $H^*$ give a field of degree $2$ with $8$ ideals and $16$
solutions; with $M(n,121)$ in step (b) $8$ images survive, with $H^*$ none. For
\texttt{DS(134505,23392,4068,[7,19215])} at $C_{15}$, $M(n,d)$ leaves $2{,}880$ images at $C_{15}$, and
$H^*$, of order $15$ modulo $19215$, leaves none. On \texttt{DS(236925,11652,573,[135,1755])},
$\gcd(k,v)=\gcd(m,n)=3$ at $C_{15}$; the multiplier $61$ ($61\equiv1231^4$, and $n_1=1231$ is the only admissible divisor of
$n=3^2\cdot1231$; of order $9$ modulo $1755$, and $\langle61\rangle=H^*$) fixes a translate by (ii), $3$ ramifies in $F$, and the chain $C_3,C_5,C_{15}$
has $2$, $20$ and $0$ images. These numbers are from the function \texttt{decide} of the program of \S\ref{sec:cert}, which
derives from a program of a machine referee of version~1.2; the referee reported the same numbers.

\section{Rows decided by several quotients}\label{sec:joins}

On 77 rows no single cyclic quotient decides. For a quotient $Q=C_p\times C_p$ of $G$ and its
$p+1$ cyclic quotients $L\colon Q\to C_p$, Fourier inversion on $Q$ gives
$p\,a(y)=\sum_L a_L(L(y))-k$ for the image $a$ of $D$ on $Q$ and its line images $a_L$; for
$Q=C_p^3$ and its $p^2+p+1$ cyclic quotients, $p^2a(y)=\sum_K a_K(K\cdot y)-(p+1)k$. Each line
image lies in the list given by Theorem~\ref{thm:main} for a cyclic quotient of $G$ (through an
automorphism of $G$ commuting with the multipliers where needed), the fibre counts on $Q$ obey
(b), and an empty set of admissible joins excludes the difference set. 59 rows are decided
over $C_p\times C_p$ and 8 over $C_p^3$, with $p$ among 3, 5, 7, 11, 13, 19, 23, 31, 37, 43, 71, 79, 103, 199, 239. On 9 rows the
images on a noncyclic quotient ($C_3\times C_3$, $C_1\times C_3\times C_3$ or $C_{11}\times C_{11}$)
were enumerated directly under (a) to (c) and the autocorrelation equations. On one row,
\texttt{DS(185136,61915,20706,[185136])}, the images at $C_{76}$ and $C_{114}$ have no common
projection to $C_{38}$ ($54$ and $60$ projections, none in common), which is impossible for one set.

\section{Results}\label{sec:results}

\begin{table}[ht]
\centering
\caption{The 1,341 rows by the quotient that decides them in the record. PH: Paley-Hadamard
parameters. First public, as in record~3.0: Zhang, Hang and Li (ZHL), D.~Schneider (DS), or none
located. Replay: decided by the replay of \S\ref{sec:cert} (only the first line was selected).
Rerun: decided by the route without class groups (\S\ref{sec:cert}).}\label{tab:fam}
\small
\begin{tabular}{lrrrrrrrr}
\toprule
Deciding quotient & Rows & PH & Cyclic $G$ & ZHL & DS & none & Replay & Rerun \\
\midrule
One coordinate, selected for the replay & 1,101 & 389 & 270 & 157 & 4 & 940 & 1,069 & 956 \\
One coordinate, not selected & 3 & 3 & 0 & 0 & 0 & 3 &  & 0 \\
Coordinate of another presentation & 4 & 4 & 0 & 0 & 0 & 4 &  & 3 \\
Linear form & 148 & 0 & 0 & 0 & 10 & 138 &  & 147 \\
Linear form, further multipliers & 3 & 0 & 0 & 0 & 0 & 3 &  & 3 \\
Linear form, $\gcd(m,n)>1$ & 5 & 0 & 0 & 0 & 2 & 3 &  & 5 \\
$C_p\times C_p$ from its lines & 59 & 59 & 0 & 0 & 0 & 59 &  & 25 \\
$C_p^3$ from its lines & 8 & 8 & 0 & 0 & 0 & 8 &  & 3 \\
Noncyclic quotient, enumeration & 9 & 9 & 0 & 0 & 0 & 9 &  & 9 \\
Two cyclic levels & 1 & 0 & 1 & 0 & 0 & 1 &  & 1 \\
\midrule
Total & 1,341 & 472 & 271 & 157 & 16 & 1,168 & 1,069 & 1,152 \\
\bottomrule
\end{tabular}
\end{table}

On the first three lines of Table~\ref{tab:fam} and the linear forms without further multipliers,
1,256 rows, the recorded deciding computation is an instance of Theorem~\ref{thm:main} at the
recorded quotient. Proposition~\ref{prop:mult}
covers 8 more, and \S\ref{sec:joins} the remaining 77. On 202 of the rows of the first
line the finders used direct image enumeration or norm lists at every level rather than the lift;
the replay redecides them by the lift, except 3 that reached its time limit.

\emph{Worked rows.} Table~\ref{tab:worked} lists five rows with their chain of levels, as
recomputed by the replay.

\begin{table}[ht]
\centering
\caption{Five worked rows (replay data). For each level $C_d$: field degree $f$, ideal orbits,
solutions $|\mathrm{Sol}(F)|$, and images.}\label{tab:worked}
\small
\begin{tabular}{p{0.37\textwidth}lp{0.43\textwidth}}
\toprule
Row & Level, coord. & Chain $d$: $f$ / ideal orbits / $|\mathrm{Sol}|$ / images \\
\midrule
\texttt{\footnotesize DS(14469,3617,904,[14469])} & $C_{21}$, 0 & 3: 2/1/12/6; 7: 2/1/4/2; 21: 4/2/24/0 \\
\texttt{\footnotesize DS(71676,8601,1032,[3,23892])} & $C_{44}$, 1 & 2: 1/1/2/2; 4: 2/2/12/12; 11: 2/2/6/3; 22: 2/2/6/6; 44: 4/4/36/0 \\
\texttt{\footnotesize DS(15375,7687,3843,[5,3075])} & $C_{15}$, 1 & 3: 2/2/18/9; 5: 4/3/90/1; 15: 8/38/7290/0 \\
\texttt{\footnotesize DS(90000,20125,4500,[5,15,1200])} & $C_{24}$, 2 & 2: 1/1/2/2; 3: 1/1/2/1; 4: 2/4/28/28; 6: 1/1/2/2; 8: 2/4/28/196; 12: 2/4/28/96; 24: 4/16/196/0 \\
\texttt{\footnotesize DS(209475,30805,4530,[105,1995])} & $C_{21}$, 0 & 3: 2/1/12/6; 7: 6/2/112/56; 21: 12/8/2688/0 \\
\bottomrule
\end{tabular}
\end{table}

\emph{Controls.} The deciders were run on keys that are Yes or All in Gordon's
table~\cite{gordonlajolla}, as stated in their reports: the norm lift on 790 keys with a usable
level, 0 No; the Paley-Hadamard norm lift on the 360 Paley-Hadamard keys with a quotient of order at
most 4000, 0 No in each of three programs; the linear form quotients on 37 noncyclic keys, 0 No; the
norm lists at every level on 1,013 cyclic keys with a runnable level, 0 No. Some control runs
stopped at their time limits; those keys are counted as not decided, not as Yes. The rerun's program kept images on all 11 of its 11 positive controls (keys with a known set: \texttt{DS(7,3,1,[7])} at $C_{7}$, \texttt{DS(13,4,1,[13])} at $C_{13}$, \texttt{DS(21,5,1,[21])} at $C_{21}$, \texttt{DS(15,7,3,[15])} at $C_{15}$ and others, in \texttt{anc/norm-controls.csv}).

\section{Certificates, replay and rerun}\label{sec:cert}

\emph{Certificates.} Each of the 1,341 rows has one JSON record (format \texttt{normeq-cert-1}) in
\texttt{anc/certificates-NN.json} (five parts, NN from 01 to 05):
the key, the method, the deciding quotient, references, the
first-public line of record~3.0 and the replay status. The records are an index, not stand-alone
proofs: only the 443 sample rows of \texttt{anc/sample-certificates-NN.json}
(four parts, NN from 01 to 04) hold the complete
solutions and images. Which program of the record found and checked each row is in
\texttt{anc/lanes.csv} and in the certificates. The field \texttt{grh} of a record is true when this
replay met a level where its own route would need an uncertified class group; it says nothing
about the row's exclusion, which does not rest on GRH (see \emph{GRH} below).

\emph{Replay.} For each of the 1,101 rows selected for the replay, a program written for this note
recomputed the chain from $C_1$ with the deciders' field, ideal and square root code and recorded
every ideal, generator and solution. The lift was computed twice: by the deciders' numpy code
(int64 sums with an assertion that every entry is below $2^{61}$) and by a lift in exact Python
integers ($T(g)$ by one Kronecker-substitution product of big integers, every filter in Python
integers). Of the 1,101 rows, the replay finished with no image at the deciding level, no level marked grh and the two lifts agreeing at every level on 1,069 rows. The two lifts disagreed on 0 rows. On the others: 9 grh; 5 not decided (too-big: field degree above the replay limit); 18 time limit. None is a disagreement: they are limits of this replay (150 s per row, then 900 s on a retry, 2,000 s for three rows at $C_{71}$, one further retry at 3,000 s, four cores). The 9 rows marked grh are Paley-Hadamard rows at $C_{121}$, $C_{331}$, $C_{457}$, $C_{701}$, where this replay's route needs the class group of a field of degree 20, 22 or 24, beyond the degree up to which it runs bnfcertify (16); their finders listed the solutions there as short vectors of ideal lattices, with no class group, so the record does not rest on GRH for them. The 5 rows not decided because of the field degree are at $C_{185}$, whose field degree (48) is above this replay's limit of 40. On 547 of the replayed rows some level used a nonprincipal ideal; in each such field bnfcertify returned 1.

\emph{Rerun without class groups.} A second program (\texttt{anc/norm\_route.py}, PARI/GP~\cite{pari2191} through
cypari2) reran all 1,341 rows from the key alone with a limit of 120 seconds per row. It
lists $\mathrm{Sol}(F)$ as in Remark~\ref{rem:noclass}, after proving the maximal order
(\texttt{nfcertify}), lifts with \eqref{eq:lift} using (a), (b), integrality and all of
\eqref{eq:image}, and for the rows of Proposition~\ref{prop:mult} uses $H^*$ or one cyclic part of
it. At a linear form it uses the reduction of the last coordinate divisible by $m$, which is a
different quotient of the same order. It joins over $C_p\times C_p$ and $C_3^3$ as in
\S\ref{sec:joins}, and at the recorded level of another presentation of $G$. It derives from a
program that a machine referee of version~1.2 wrote apart from the record's programs; by its report and
run files that program decided 1,095 rows this way (of the other 246, 165 were not run by it, 37 are joins that its search did not finish, and 44 stopped at its limits). This rerun decided 1,152 of the 1,341 rows: 1,103 at a cyclic level of the recorded order with $M(n,d)$, 8 with the group of Proposition~\ref{prop:mult}, 3 at a coordinate of another presentation, 37 by joins and 1 by two levels. On the others it stopped: 45 at the time limit, 105 with PARI's stack overflow error (1 GB stack) and 39 at a size limit (joins with too many tuples of line images, and $C_p^3$ with $p>3$). At the 3,564 levels that it shares with the replay, the numbers of solutions and of images agree on 3,564 and differ on 0. Together the replay and the rerun decide 1,277 rows; the 64 others are 20 one coordinate, selected for the replay; 3 one coordinate, not selected; 1 coordinate of another presentation; 1 linear form; 34 $C_p\times C_p$ from its lines; 5 $C_p^3$ from its lines (by line of Table~\ref{tab:fam}).

\emph{Ancillary check.} \texttt{anc/check.py}, which uses only the Python standard library, replays
the 443 sample certificates: it recomputes $H$, its orbits and $\Phi_d$, checks
$\alpha\cj\alpha=n$ and $H$-invariance for every stored $\alpha$, and redoes the lift~\eqref{eq:lift}
at every level. All 443 pass. It does not recheck that the stored solutions are all of them
(that needs the ideals, which the replay recomputes with PARI/GP) nor the value sets of (b) and (c);
it takes both as inputs.

\emph{GRH.} A generator checked exactly is unconditional, nonprincipality was used only with
\texttt{bnfcertify}, and the short vector route uses neither. For the 240 rows outside the
replay, the programs that decided them, as their finders' reports describe them, list the solutions
as short vectors of ideal lattices, use class groups only where \texttt{bnfcertify} proved them, or
enumerate images without number fields; so none of these exclusions assumes GRH. Not every report
says so in words.

\section{Limits and provenance}\label{sec:limits}

\begin{itemize}
\item No human has read the argument, the programs or the data. A human reader for
Lemma~\ref{lem:norm}, Theorem~\ref{thm:main} and Proposition~\ref{prop:mult} is wanted.
\item Rows decided by neither rerun (64) rest on the record's two programs and its critic.
\item 32 of the 1,101 rows selected for the replay were not decided by it (9 grh; 5 not decided (too-big: field degree above the replay limit); 18 time limit); the rerun decided 12 of them.
\item The completeness of $\mathrm{Sol}(F)$ rests on PARI/GP's ideal factorisation and exact short
vector enumeration (rerun), or on \texttt{bnfisprincipal} with exact checks and \texttt{bnfcertify}
(replay).
\item The first-public lines are those of record~3.0~\cite{rec30} (published 24 December 2026, built
on record~2.9~\cite{rec29}), which holds candidate corrections that no human has checked. The
literature was read only in part: the paper of Zhang, Hang and Li in full, Sections~2 to~4 of
Baumert and Gordon in the arXiv version, the cited statements of Yamamoto, of Lv and Li and of Liu,
Feng and Feng, the file \texttt{checks/check3439.gp} and the proof text for $v=3439$ of
Kumar's repository, the abstracts of Zhang and Huang, of K\"olsch, of Borwein and Mossinghoff and of
Arasu, Gordon and Zhang~\cite{agz2019}; the other works are cited from bibliographic data.
\end{itemize}

\emph{Provenance and AI use.} Human understanding: none. The rows were found by Claude Code sessions
running Claude Opus~5.5 and Claude Fable~5.2 (Anthropic), each with a second program written apart,
and reviewed by critic sessions of GPT (Codex, OpenAI), as recorded in record~3.0. This note, its
certificates and the replay were written by a Claude Opus~5.5 session on 23 and 24 December 2026;
versions~1.1 and~1.2 (24 December 2026, Claude Opus~5.6) applied reviews by Claude Fable~5.2 and by
GPT (OpenAI Codex, requested configuration GPT~6.3 Astra). Version~1.3 (1 January 2027, Claude
Opus~5.6) applies a cold review by a Claude machine referee, adds Proposition~\ref{prop:mult}, the
route without class groups and its rerun, and moves the project bookkeeping to
\texttt{anc/lanes.csv}; the verdicts, the replay data and the sample are those of version~1.0.
Versions~1.4 and~1.5 change only the format of two ancillary files (uncompressed JSON, split into
parts of at most 3.5~MiB, instead of gzip JSON lines), because the preprint server accepts neither
nested archives nor text files over 4~MiB. All
mathematics, code and text are machine-written. Nothing here is claimed to be verified, new or
published beyond what the cited records state. Data and programs: the ancillary files of this note;
a separate Zenodo data record for this note had not been deposited when this version was written.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}